\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[margin=25mm]{geometry}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\newcommand{\D}{\mathsf D}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Long minimal zero-sum sequences in discrete Euclidean balls}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}

\date{}
\begin{document}
\begin{abstract}
Let $\D(\B_m^{(d)})$ be the maximum length of a minimal zero-sum sequence over the integer points in the Euclidean ball of radius $m$ centred at the origin in $\R^d$.
In 2025, Girard and Plagne conjectured that for $d\ge 2$ and $m\ge\sqrt d$ this maximum is attained by a sequence with exactly $d+1$ distinct elements.
They determined the asymptotic value of the maximum under this restriction for $d=2,3$.
We prove that for each $d\ge 2$, $\D(\B_m^{(d)})=\sqrt{(d+1)^{d+1}/d^d}\,m^d+O_d(m^{d-1})$ and that every extremal sequence has exactly $d+1$ distinct elements for all sufficiently large $m$.
\end{abstract}
\maketitle

\section{Introduction}

Let $\langle\cdot,\cdot\rangle$ denote the Euclidean inner product and $\norm{\cdot}$ the associated norm.
For integers $d\ge 1$ and $m\ge1$, let $\B_m^{(d)}=\{x\in\Z^d:\norm{x}\le m\}$.

Let $X$ be a subset of an abelian group $G$.
Sequences over $X$ are unordered and may contain repetitions.
We identify each $g\in G$ with the sequence of length one consisting of $g$.
In a product of sequences the multiplicities add.
For $k\ge0$, let $g^k$ denote the sequence of $k$ elements equal to $g$.
For a sequence $S=g_1\cdot \ldots \cdot g_l$ over $X$, let $|S|=l$, $\sigma(S)=\sum_{i=1}^l g_i$, $\mathsf v_g(S)=|\{i:g_i=g\}|$ and $\supp(S)=\{g\in G:\mathsf v_g(S)>0\}$.
For a subsequence $T$ of $S$, we use $T\mid S$ and denote by $ST^{-1}$ the sequence with multiplicities $\mathsf v_g(S)-\mathsf v_g(T)$.
We call $S$ a zero-sum sequence if $\sigma(S)=0$ and zero-sum free if $\sigma(T)\ne0$ for every nonempty $T\mid S$.
A nonempty zero-sum sequence is minimal if every proper subsequence is zero-sum free.
We set empty maxima equal to zero.
For finite $X$, the Davenport constant $\D(X)$ is the maximum length of a minimal zero-sum sequence over $X$.
We call such a sequence of length $\D(X)$ extremal.
We study $\D(\B_m^{(d)})$ and the support sizes of the extremal sequences.

For finite abelian groups, Gao and Geroldinger \cite[Sections 1 and 2]{GG} survey the Davenport constant and the associated inverse problems.
In this case $\D(G)$ is also the smallest integer $l$ such that every sequence of length $l$ over $G$ has a nonempty zero-sum subsequence.
Davenport related $\D(G)$ to factorization in the ring of integers of a number field with ideal class group $G$ \cite[Section 1]{GG}.
Among the principal ideals generated by irreducible elements, the maximum number of prime ideal factors, counted with multiplicity, is $\D(G)$.
In 1969 van Emde Boas \cite[Section 1]{vEB} studied minimal zero-sum sequences over subsets $X$ of finite abelian groups $G$ and denoted $\D(X)$ by $\mu(G,X)$.
For $X\subseteq\Z^d$ with $0\ne g\in X$, no length forces a nonempty zero-sum subsequence, since $g^l$ is zero-sum free for every $l\ge1$.

Subsets of $\Z^d$ arise in the study of direct-sum decompositions of modules.
In the setting of Baeth and Geroldinger \cite[Section 6]{BG}, the isomorphism classes of modules form a Krull monoid.
Suppose that its class group is $\Z^d$ and let $X$ be the set of classes containing prime divisors.
For $X\subseteq\B_m^{(d)}$, Baeth and Geroldinger \cite[Section 6, B.2]{BG} asked for bounds on arithmetical invariants in terms of $m$ and for exact formulas when $X$ has a simple geometric description.
For the Davenport constant, $\D(X)\le\D(\B_m^{(d)})$, with equality for $X=\B_m^{(d)}$.

For $m\ge2$ we have $\D([-m,m]\cap\Z)=2m-1$ \cite[Corollary 2]{PT}.
Since $\gcd(m,m-1)=1$, the sequence consisting of $m-1$ elements equal to $m$ and $m$ elements equal to $1-m$ is extremal.
For each $d\ge2$, Plagne and Tringali \cite[Theorem 5]{PT} proved that $\D([-m,m]^d\cap\Z^d)$ has order $m^d$.
The inclusions
\[
 [-m/\sqrt d,m/\sqrt d]^d\cap\Z^d\subseteq\B_m^{(d)}
 \subseteq[-m,m]^d\cap\Z^d
\]
show that $\D(\B_m^{(d)})$ also has order $m^d$, but do not determine the leading constant.

Let $S$ be a minimal zero-sum sequence over $\B_m^{(d)}$ whose support spans $\R^d$.
The relation $\sum_{g\in\supp(S)}\mathsf v_g(S)g=0$ implies $|\supp(S)|\ge d+1$.
If $|\supp(S)|=d+1$, the matrix with columns in $\supp(S)$ has a one-dimensional kernel.
The multiplicities are the absolute values of the maximal minors divided by their greatest common divisor.
Baeth, Geroldinger, Grynkiewicz and Smertnig \cite[Theorem 3.10]{BGGS} obtained the corresponding formula for $|S|$.
The sum of the absolute values of the maximal minors is $d!$ times the volume of the simplex with vertex set $\supp(S)$.
Thus $|S|$ equals $d!$ times this volume if and only if the maximal minors are relatively prime.

For an integer $k\ge1$ and a finite set $X$, let $\D^{(k)}(X)$ denote the maximum of $|S|$ over all minimal zero-sum sequences $S$ over $X$ with $|\supp(S)|=k$.
In 2025 Girard and Plagne \cite[Theorems 2 and 5]{GP} introduced this invariant and proved that, as $m\to\infty$,
\[
 \D^{(3)}(\B_m^{(2)})\sim\frac{3\sqrt3}{2}m^2
 \quad\text{and}\quad
 \D^{(4)}(\B_m^{(3)})\sim\frac{16}{3\sqrt3}m^3.
\]
For arbitrary support their upper bounds \cite[Theorems 1 and 4]{GP} yield
\[
 \limsup_{m\to\infty}\frac{\D(\B_m^{(2)})}{m^2}\le\frac{5\pi}{4}
 \quad\text{and}\quad
 \limsup_{m\to\infty}\frac{\D(\B_m^{(3)})}{m^3}\le\frac{1372\pi}{81}.
\]
Thus even in these two dimensions the upper bounds exceed the constants attained by the constructions with $d+1$ distinct elements.
Let $b_d=\sqrt{(d+1)^{d+1}/d^d}$.
Girard and Plagne \cite[Conjecture 1]{GP} proposed the following conjecture.

\begin{conjecture}\label{conj:GP}
Let $d\ge 2$ be an integer.
For every integer $m\ge\sqrt d$ we have $\D(\B_m^{(d)})=\D^{(d+1)}(\B_m^{(d)})$.
Moreover, $\D^{(d+1)}(\B_m^{(d)})\sim b_dm^d$ as $m\to\infty$.
\end{conjecture}

We determine the leading constant for arbitrary support and the support size of every extremal sequence for all sufficiently large $m$.
The subscripts on $O$ indicate the parameters on which the implied constant and the starting point of the estimate may depend.

\begin{theorem}\label{thm:main}
For each integer $d\ge2$ there is an integer $m_0(d)$ such that for all $m\ge m_0(d)$ every extremal sequence $S$ over $\B_m^{(d)}$ satisfies $|\supp(S)|=d+1$.
Consequently,
\[
 \D(\B_m^{(d)})=\D^{(d+1)}(\B_m^{(d)})=b_d m^d+O_d(m^{d-1}).
\]
\end{theorem}

It remains open whether $\D(\B_m^{(d)})=\D^{(d+1)}(\B_m^{(d)})$ for every integer $m\ge\sqrt d$ as in Conjecture~\ref{conj:GP}.
For each $m$, this equality is equivalent to the existence of an extremal sequence with $d+1$ distinct elements.
For instance, $\D(\B_2^{(2)})=\D^{(3)}(\B_2^{(2)})=5$, although some extremal sequences have five distinct elements, as shown in Section~\ref{sec:small}.

A related inverse problem concerns the multiplicities in extremal sequences.
For a cyclic group $C_n$ of order $n\ge2$, Gao, Geroldinger and Grynkiewicz \cite{GGG} studied whether every minimal zero-sum sequence of length $2n-1$ over $C_n^2$ contains an element of multiplicity $n-1$.
For $\B_m^{(d)}$, Theorem~\ref{thm:main} and Proposition~\ref{prop:stable} imply that each of the $d+1$ multiplicities in an extremal sequence is asymptotic to $b_dm^d/(d+1)$ as $m\to\infty$.

In Section~\ref{sec:simplex} we construct $d+1$ lattice points close to the vertices of a regular simplex so that the maximal minors are relatively prime.
For $|\supp(S)|>d+1$ the kernel of the matrix of support vectors has dimension at least two, and the formula for $|S|$ in terms of minors no longer applies.
In Section~\ref{sec:arbitrary} we count subsequence sums in disjoint blocks and pass to quotients to obtain the weighted determinant bound of Theorem~\ref{thm:weighted}.
Let $S$ be a minimal zero-sum sequence over $\B_m^{(d)}$ with $|S|=(b_d+o(1))m^d$.
By Proposition~\ref{prop:stable}, all but $o(m^d)$ elements of $S$ lie at $d+1$ points which, after division by $m$ and passage to a subsequence, converge to the vertices of a regular simplex.
If $S$ is extremal, Lemma~\ref{lem:expand} excludes any further point of $\supp(S)$ for all sufficiently large $m$.

\section{Sequences with support of size $d+1$}\label{sec:simplex}

For $x_0,\ldots,x_d$ in the Euclidean unit ball of $\R^d$, let
\[
 V(x_0,\ldots,x_d)=\left|\det\begin{pmatrix}x_0&\cdots&x_d\\1&\cdots&1\end{pmatrix}\right|.
\]
Then $V(x_0,\ldots,x_d)\le b_d$, with equality precisely when the $x_i$ are unit vectors and $\langle x_i,x_j\rangle=-1/d$ for $i\ne j$.
Indeed, after multiplication of the last row by $1/\sqrt d$, each column has norm at most $\sqrt{1+1/d}$, and the assertion follows from Hadamard's inequality and its equality condition.
Such vectors exist by projecting the standard basis of $\R^{d+1}$ onto the hyperplane perpendicular to $(1,\ldots,1)$ and normalizing.
They satisfy $\sum_{i=0}^d x_i=0$, and any $d$ of them are linearly independent.

For partial sums we need the following form of the Steinitz lemma \cite[Theorem 1 and Section 1.2]{Steinitz}.

\begin{lemma}\label{lem:steinitz}
Let $s,l$ be positive integers and let $a>0$.
If $v_1,\ldots,v_l\in\R^s$ satisfy $\sum_{i=1}^l v_i=0$ and $\norm{v_i}\le a$ for $1\le i\le l$, then there is a permutation $\tau$ of $\{1,\ldots,l\}$ such that $\norm{\sum_{i=1}^j v_{\tau(i)}}\le sa$ for every $j\in\{1,\ldots,l\}$.
\end{lemma}

\begin{proposition}\label{prop:small}
For each $d\ge 2$ and all sufficiently large $m$,
\[
 b_dm^d-O_d(m^{d-1})\le \D^{(d+1)}(\B_m^{(d)})\le b_dm^d.
\]
\end{proposition}
\begin{proof}
For the upper bound, let $S$ be a minimal zero-sum sequence over $\B_m^{(d)}$ with $|\supp(S)|=d+1$ and let $s=\dim\langle\supp(S)\rangle_{\R}$.
Suppose first that $s<d$.
The matrix of the support vectors has $s$ linearly independent rows.
Projection onto the corresponding coordinate axes has rank $s$ on $\langle\supp(S)\rangle_{\R}$ and hence is injective on this space.
The projected vectors have norm at most $m$, so by Lemma~\ref{lem:steinitz} we can order them with all partial sums in $[-sm,sm]^s$.
The partial sums of lengths $0,\ldots,|S|-1$ are distinct, since otherwise the intervening elements of $S$ would form a nonempty proper zero-sum subsequence by injectivity.
Counting lattice points yields $|S|\le (2sm+1)^s=O_d(m^{d-1})$.
For $s=d$, let $\supp(S)=\{a_0,\ldots,a_d\}$.
For $0\le i\le d$, let $b_i'$ be $(-1)^i$ times the determinant obtained by omitting $a_i$ from $(a_0,\ldots,a_d)$.
Appending any row of $(a_0,\ldots,a_d)$ to the bottom of the matrix produces a square matrix with two equal rows.
The resulting determinant is zero, and expansion along the last row yields $\sum_{i=0}^d b_i'a_i=0$ componentwise.
Since the matrix has rank $d$, the vector $(b_i')_{i=0}^d$ is nonzero and spans the kernel.
The positive multiplicity vector of $S$ belongs to this kernel, so all $b_i'$ have the same nonzero sign.
Dividing $(|b_i'|)_{i=0}^d$ by the greatest common divisor of its entries yields a primitive integral vector.
Every integral vector in this kernel is an integer multiple of the primitive vector, since the denominator of a reduced rational multiplier must divide every entry.
Minimality now forces the multiplicity vector of $S$ to be the primitive vector.
Expanding along the last row, we obtain $|S|\le\sum_{i=0}^d |b_i'|=m^d V(a_0/m,\ldots,a_d/m)\le b_dm^d$.

For the lower bound, let $u_0,\ldots,u_d$ be the vertices of a regular simplex on the unit sphere with centre zero.
Let $e_1,\ldots,e_d$ be the standard basis of $\R^d$.
By Gram--Schmidt orthogonalization followed by an orthogonal change of basis, we may assume that $u_j\in\langle e_1,\ldots,e_j\rangle_{\R}$ for $1\le j\le d$.
Let $t=m-2d(d+1)$.
For $1\le j\le d$, round the first $j$ entries of $tu_j$ to nearest integers, set entry $j+1$ equal to $1$ if $j<d$, and set all later entries equal to zero.
Let $a_j$ be the resulting vector and let $a_0=e_1-\sum_{j=1}^d a_j$.
Then $\norm{a_j-tu_j}\le d+1$ for $j\ge 1$ and $\norm{a_0-tu_0}\le 1+d(d+1)$, so all $a_j$ belong to $\B_m^{(d)}$ for large $m$.

The greatest common divisor of the maximal minors is $1$, since
\[
 1=\det(e_1,a_1,\ldots,a_{d-1})
   =\det\Big(\sum_{j=0}^d a_j,a_1,\ldots,a_{d-1}\Big).
\]
The matrix in the first determinant is upper triangular with diagonal entries $1$.
By linearity in the first column the second determinant is an integer linear combination of the maximal minors.
Since $a_j/m\to u_j$ and the limiting signed minors are all equal and nonzero, the $a_j$ are distinct and the signed minors all have the same nonzero sign for large $m$.
For these columns let $b_i'$ be the signed minors defined in the proof of the upper bound, and let $S=\prod_{i=0}^d a_i^{|b_i'|}$.
Since the maximal minors have greatest common divisor $1$, the multiplicity vector of $S$ is the primitive positive relation, whence $S$ is a minimal zero-sum sequence.
By multilinearity and $a_i=mu_i+O_d(1)$, we obtain $|S|=m^d V(a_0/m,\ldots,a_d/m)=b_dm^d+O_d(m^{d-1})$.
\end{proof}

\section{An estimate for arbitrary support}\label{sec:arbitrary}

A quotient of $\Z^d$ may have torsion.
We therefore work with a finitely generated abelian group $G$ and its torsion subgroup $T$.
For an integer $s\ge0$, let $\Lambda$ be a lattice of rank $s$ in $\R^s$ and let $\pi:G\to\Lambda$ be a surjective homomorphism with kernel $T$.
Denote the covolume of $\Lambda$ by $\det\Lambda$, with $\det\Lambda=1$ if $s=0$, and let
\[
 n=\frac{|T|}{\det\Lambda}.
\]
The covering radius of $\Lambda$ is the supremum, over $x\in\R^s$, of the distance from $x$ to $\Lambda$.
We let the group, lattice and homomorphism vary along a sequence with $s$ constant and the covering radius of $\Lambda$ tending to zero.
The Voronoi cell at a lattice point consists of all points at least as close to it as to any other lattice point.
These cells tile $\R^s$ with disjoint interiors and have volume $\det\Lambda$, since they are lattice translates of a fundamental region.
For $s>0$ we have $n\to\infty$, since a Voronoi cell of $\Lambda$ has volume $\det\Lambda$ and is contained in the ball of radius equal to the covering radius.

Let $S=g_1\cdot\ldots\cdot g_l$ be a minimal zero-sum sequence over $G$ with $\norm{\pi(g_i)}\le 1$.
For a vector of real weights $c=(c_1,\ldots,c_l)$ indexed by the positions in $S$, let
\[
 \Delta(S,c)=\max_{1\le i_0<\cdots<i_s\le l}
 \left|\det\begin{pmatrix}
 \pi(g_{i_0})&\cdots&\pi(g_{i_s})\\
 c_{i_0}&\cdots&c_{i_s}
 \end{pmatrix}\right|.
\]
The weights may differ at equal elements.

\begin{theorem}\label{thm:weighted}
Let $s\ge0$ and let the covering radius of $\Lambda$ tend to zero.
For every minimal zero-sum sequence $S=g_1\cdot \ldots \cdot g_l$ over $G$ with $\norm{\pi(g_i)}\le1$ and every choice of real weights $|c_i|\le1$, we have
\begin{equation}\label{eq:weighted}
 \frac{1}{n}\left|\sum_{i=1}^l c_i\right|\le \Delta(S,c)+o(1).
\end{equation}
\end{theorem}

For $G=\Z^d$, $\pi(x)=x/m$ and $c_i=1$, we have $n=m^d$ and $\Delta(S,c)\le b_d$.
In the proof of Theorem~\ref{thm:weighted}, weights other than $1$ occur when we pass to a quotient.

For a finite index set $F$ and $w\in\R^F$, let $\supp(w)=\{j\in F:w_j\ne0\}$.
Inequalities between vectors are understood componentwise.

\begin{lemma}\label{lem:blocks}
Suppose that $s>0$.
Then $l=O_s(n)$.
List the distinct elements of $S$ as $a_1,\ldots,a_{|\supp(S)|}$ in nonincreasing order of multiplicity, with ties in any order.
The $a_j$ may vary along the sequence of groups.
We extend the list of multiplicities by zeros, so $\mathsf v_{a_j}(S)=0$ by convention for $j>|\supp(S)|$.
After passage to a subsequence there are numbers $p_j\ge 0$ for $j\ge1$ and vectors $x_j$ for $j$ with $p_j>0$ such that
\[
 p_j=\lim\frac{\mathsf v_{a_j}(S)}n,\qquad x_j=\lim\pi(a_j)\quad(p_j>0).
\]
For $J=\{j:p_j>0\}$ we have
\begin{equation}\label{eq:tight}
 \lim\frac{l}{n}=\sum_{j\in J}p_j,\qquad \sum_{j\in J}p_jx_j=0.
\end{equation}
We may pass to a further subsequence along which, for every finite $F\subseteq J$ and every $u\in\Z^F$, the equality $\sum_{j\in F}u_ja_j=0$ either holds eventually or fails eventually.
Let $W_F$ be the real span of the $u\in\Z^F$ for which $\sum_{j\in F}u_ja_j=0$ holds eventually.
Let $X_F$ have columns $x_j$, $j\in F$, and let $r_F=\rank X_F$.
If $\ker X_F$ contains a vector with all entries positive, then
\begin{equation}\label{eq:relations}
 \dim W_F\ge |F|-r_F-1,\qquad W_F\cap\R_{\ge 0}^{F}=\{0\}.
\end{equation}
\end{lemma}
\begin{proof}
We first count subsequence sums in disjoint blocks of $S$.
For an integer $b\ge1$, let $S=U_1\cdot \ldots \cdot U_k$ with $1\le |U_i|\le b$.
The vectors $\pi(\sigma(U_i))$ have sum zero and norm at most $b$.
By Lemma~\ref{lem:steinitz} we may number the blocks so that $\norm{\sum_{j=1}^i\pi(\sigma(U_j))}\le sb$ for $1\le i\le k$.
For a sequence $U$ let $\Sigma_0(U)=\{\sigma(V):V\mid U\}$, including the empty sum.
We claim that the sets $\sum_{j<i}\sigma(U_j)+(\Sigma_0(U_i)\setminus\{0,\sigma(U_i)\})$ are pairwise disjoint.
Otherwise, for some $i<j$ there are nonempty proper subsequences $V_i\mid U_i$ and $V_j\mid U_j$ with $\sigma(V_i)=\sum_{t=i}^{j-1}\sigma(U_t)+\sigma(V_j)$.
Then $(U_iV_i^{-1})\cdot\prod_{i<t<j}U_t\cdot V_j$ is a nonempty proper zero-sum subsequence of $S$, a contradiction.
Each translated set projects into the ball of radius $sb+b$.
Once the covering radius is at most $1$, the Voronoi cells at the lattice points in this ball lie in the ball of radius $(s+1)b+1$.
Each cell has volume $\det\Lambda$ and each lattice point has $|T|$ preimages in $G$.
Thus there is a constant $K_s$ depending only on $s$ such that
\begin{equation}\label{eq:blocks}
 \sum_i (|\Sigma_0(U_i)|-2)\le K_s b^s n.
\end{equation}
For the estimate of $l$, order the elements of $S$ by Lemma~\ref{lem:steinitz} with $a=1$ applied to their projections.
The partial sums of lengths $0,\ldots,l-1$ are distinct in $G$ by minimality and project into the ball of radius $s$.
Counting the lattice points in this ball with their $|T|$ preimages yields $l=O_s(n)$.

For an integer $b\ge2$ we next estimate $\sum_{j>3^{b-1}}\mathsf v_{a_j}(S)$.
Let $U_1\cdot\ldots\cdot U_k\mid S$ with $k$ as large as possible subject to $|U_i|=b$ and $|\Sigma_0(U_i)|=2^b$ for $1\le i\le k$.
With each remaining element in a block of length one, \eqref{eq:blocks} yields $k(2^b-2)\le K_s b^s n$.
Let $U$ be a longest subsequence of $S(U_1\cdot\ldots\cdot U_k)^{-1}$ with $|\Sigma_0(U)|=2^{|U|}$.
If $|U|\ge b$, any subsequence of $U$ of length $b$ would contradict the maximality of $k$.
Thus $|U|\le b-1$.
For every $g\mid S(U_1\cdot\ldots\cdot U_k)^{-1}$ we have $g\in\Sigma_0(U)-\Sigma_0(U)$.
Indeed, otherwise $g\nmid U$ and the sets $\Sigma_0(U)$ and $g+\Sigma_0(U)$ would be disjoint, whence $|\Sigma_0(U\cdot g)|=2^{|U|+1}$, contrary to the choice of $U$.
In a difference of two subsequence sums each index of $U$ contributes with multiplier $-1$, $0$ or $1$.
Thus $S(U_1\cdot\ldots\cdot U_k)^{-1}$ has at most $3^{b-1}$ distinct elements.
The first $3^{b-1}$ multiplicities in our ordering therefore sum to at least $l-kb$, and
\[
 \frac1n\sum_{j>3^{b-1}}\mathsf v_{a_j}(S)\le\frac{kb}{n}\le\frac{K_s b^{s+1}}{2^b-2}.
\]
The right side tends to zero as $b\to\infty$, uniformly once the covering radius is at most $1$.
Since $l/n$ is bounded, a diagonal subsequence yields the limits $p_j$ for all $j$.
For $j\in J$ the elements $a_j$ are eventually present and $\norm{\pi(a_j)}\le1$.
There are only countably many pairs $(F,u)$, so by a further diagonal choice all $\pi(a_j)$ with $j\in J$ converge and, for each pair $(F,u)$, the equality $\sum_{j\in F}u_ja_j=0$ eventually holds or eventually fails.
The uniform estimate for the tail permits passage to the limit in $l=\sum_j\mathsf v_{a_j}(S)$ and $0=\sum_{j=1}^{|\supp(S)|}\mathsf v_{a_j}(S)\pi(a_j)$ after division by $n$, proving \eqref{eq:tight}.

We now prove $\dim W_F\ge |F|-r_F-1$.
Let $z\in\ker X_F$ with $z_j>0$ for all $j\in F$.
Assume to the contrary that $\dim W_F<|F|-r_F-1$.
Then $\dim(\R^F/W_F)\ge r_F+2$, so for some $I\subseteq F$ of size $r_F+2$ the standard basis vectors indexed by $I$ are independent modulo $W_F$.
For a large integer $b$ consider the block $\prod_{j\in F}a_j^{\lfloor bz_j\rfloor}$.
Let $\eta=\frac14\min_{j\in F}(p_j/z_j)$.
For each such $b$ we eventually have $\mathsf v_{a_j}(S)\ge np_j/2$ for all $j\in F$ and $\eta n/b\ge1$.
Hence $S$ contains at least $\lfloor 2\eta n/b\rfloor\ge\eta n/b$ disjoint blocks of this form.
Consider the sums obtained within one block by varying the multiplicity of $a_j$ from $0$ to $\lfloor bz_j\rfloor$ for $j\in I$ and using no other elements.
The difference of two distinct multiplicity vectors is nonzero and supported on $I$, so it does not belong to $W_F$.
For each $b$ there are only finitely many such differences, and eventually none is a relation among the $a_j$.
Thus each block has at least $\prod_{j\in I}(\lfloor bz_j\rfloor+1)\ge b^{r_F+2}\prod_{j\in I}z_j$ distinct subsequence sums.

For the upper bound we count the translated sums in the span of the $x_j$, $j\in F$, and its orthogonal complement.
Since $\sum_{j\in F}z_jx_j=0$ and $\norm{\pi(a_j)}\le1$, rounding down changes the projected sum by at most $|F|$, so
\[
 \Big\|\sum_{j\in F}\lfloor bz_j\rfloor\pi(a_j)\Big\|
 \le |F|+b\sum_{j\in F}z_j\norm{\pi(a_j)-x_j}.
\]
For each $b$ we eventually have $b\sum_{j\in F}z_j\norm{\pi(a_j)-x_j}\le1$.
For integers $0\le m_j\le\lfloor bz_j\rfloor$, the sum $\sum_{j\in F}m_j\pi(a_j)$ has norm at most $b\sum_{j\in F}z_j$ and differs from $\sum_{j\in F}m_jx_j$ by a vector of norm at most $1$.
Thus its orthogonal projection onto $\langle x_j:j\in F\rangle_{\R}^{\perp}$ has norm at most $1$.
With the remaining elements in singleton blocks, Lemma~\ref{lem:steinitz} with $a=|F|+1$ bounds the norms of the projected translating sums by $s(|F|+1)$.
The Voronoi cells at the projected sums therefore lie in a product of balls of radii $O_{s,F,z}(b)$ in dimension $r_F$ and $O_{s,F}(1)$ in dimension $s-r_F$.
By disjointness in $G$ and the count in the proof of \eqref{eq:blocks},
\[
 \frac{\eta n}{b}\left(b^{r_F+2}\prod_{j\in I}z_j-2\right)
 = O_{s,F,z}(b^{r_F}n).
\]
After division by $nb^{r_F}$ the left side tends to infinity with $b$, a contradiction.

Finally, assume to the contrary that $W_F$ contains a nonzero vector $w\ge0$.
The vectors in $W_F$ vanishing on $F\setminus\supp(w)$ form a rational subspace.
Approximating $w$ in a rational basis of this subspace yields a rational vector positive on $\supp(w)$ and zero elsewhere.
Express this vector in a basis of $W_F$ consisting of integral relations which hold eventually.
The multipliers are rational, so clearing denominators yields a nonzero nonnegative integral relation independent of $n$.
Since $\mathsf v_{a_j}(S)\to\infty$ for every $j\in F$, this relation eventually determines a nonempty proper zero-sum subsequence of $S$, a contradiction.
\end{proof}

Let $s>0$ and $|c_i|\le1$ for each $i$.
On the subsequence of Lemma~\ref{lem:blocks}, $J=\varnothing$ implies $|\sum_i c_i|/n\le l/n\to0$ by \eqref{eq:tight}, proving \eqref{eq:weighted}.
Suppose $J\ne\varnothing$.
Passing to a further subsequence, we may assume that for each $j\in J$ the average of the weights $c_i$ with $g_i=a_j$ tends to a limit $c_j^*$.
Since $|c_i|\le1$, the tail estimate in Lemma~\ref{lem:blocks} yields $\sum_i c_i/n\to\sum_{j\in J}p_jc_j^*$.
Replacing all weights by their negatives if necessary, we may assume that $\sum_{j\in J}p_jc_j^*\ge0$.
Let $r=\dim\langle x_j:j\in J\rangle_{\R}$.
For finite sets $F\subseteq J$ increasing to $J$, we approximate $(p_j)_{j\in J}$ by vectors $z\in\R^F$ satisfying
\begin{equation}\label{eq:interior}
 X_Fz=0,\qquad 0<z_j<p_j\quad(j\in F).
\end{equation}
Extending $z$ by zeros on $J\setminus F$, we require $\sum_{j\in J}|p_j-z_j|\to0$.
Let all the sets $F$ contain the indices of a common basis of $\langle x_j:j\in J\rangle_{\R}$.
If $J$ is finite, let $F=J$ throughout this approximation.
By \eqref{eq:tight}, $\sum_{j\in F}p_jx_j\to0$.
The coordinates of $-\sum_{j\in F}p_jx_j$ in this basis tend to zero.
Adding them to the corresponding $p_j$ and keeping the other entries unchanged yields a relation $(p'_j)_{j\in F}$.
Only the entries at the $r$ basis indices have changed, so eventually all $p'_j>0$ and $\max_{j\in F}p'_j/p_j\to1$.
Multiplying all $p'_j$ by a positive factor tending to $1$ and smaller than both $1$ and $\min_{j\in F}p_j/p'_j$ yields \eqref{eq:interior}.
Since $\sum_{j\in J}p_j<\infty$, the resulting vectors satisfy $\sum_{j\in J}|p_j-z_j|\to0$.

Suppose $r=s$ and let $F\subseteq J$ be finite with $\rank X_F=s$.
For each set of $s+1$ columns of $X_F$, form the vector of signed maximal minors as in Proposition~\ref{prop:small} and extend it by zeros to $F$.
Let $\mathcal Q_F$ consist of all nonzero nonnegative vectors so obtained, allowing either overall sign.

Every nonnegative vector in $\ker X_F$ is a nonnegative linear combination of vectors in $\mathcal Q_F$.
For $0\ne w\in\ker X_F$ with $w\ge0$, let $q$ have minimum support size among the nonzero nonnegative relations with $\supp(q)\subseteq\supp(w)$.
The columns indexed by $\supp(q)$ have a one-dimensional space of relations.
Otherwise, adding a suitable multiple of an independent relation to $q$ would make a positive entry zero while keeping all entries nonnegative, contrary to the choice of $q$.
All but one of the columns indexed by $\supp(q)$ form a basis of their span.
Extend this basis to a basis of $\R^s$ using columns of $X_F$ and adjoin the remaining column indexed by $\supp(q)$.
The resulting $s+1$ columns have rank $s$, so their vector of signed minors is a positive multiple of $q$ for one of the two signs.
Subtracting from $w$ the largest multiple of this vector that preserves nonnegativity reduces the support size.
The assertion follows by induction on $|\supp(w)|$.

\begin{lemma}\label{lem:full}
Let $F\subseteq J$ be finite with $\rank X_F=s$ and let $z$ satisfy \eqref{eq:interior}.
If $z=\sum_{q\in\mathcal Q_F}\alpha_q q$ with $\alpha_q\ge0$, then $\sum_q\alpha_q\le1$.
More precisely, there is a linear functional $f$ on $\ker X_F$ with kernel $W_F$ such that
\begin{equation}\label{eq:height}
 f(q)\ge 1\quad(q\in\mathcal Q_F),\qquad f(z)\le 1.
\end{equation}
\end{lemma}
\begin{proof}
We first show that $W_F$ has codimension one in $\ker X_F$.
For each eventual integral relation $u$, applying $\pi$ and passing to the limit yields $X_Fu=0$.
Hence $W_F\subseteq\ker X_F$.
Since $z>0$, \eqref{eq:relations} yields $z\notin W_F$ and $\dim W_F\ge |F|-s-1$.
Now $\dim\ker X_F=|F|-s$, so $\dim W_F=|F|-s-1$.
Let $f$ be a linear functional on $\ker X_F$ with kernel $W_F$.
By \eqref{eq:relations}, $f$ does not vanish on any nonzero nonnegative relation.
If $f$ had opposite signs on two such relations, a positive linear combination of them would belong to $W_F$, a contradiction.
After a change of sign and a rescaling if necessary, we have $\min_{q\in\mathcal Q_F} f(q)=1$.
Let $q_0\in\mathcal Q_F$ satisfy $f(q_0)=1$.

It remains to prove $f(z)\le1$.
Assume to the contrary that $f(z)>1$.
Then $z/f(z)-q_0\in W_F$.
In the formula for $q_0$, replace each $x_j$ by $\pi(a_j)$ and keep the order of the columns and the overall sign.
Denote the resulting vector by $q'$.
We have $q'\to q_0$ and $\sum_{j\in F}q'_j\pi(a_j)=0$.
In a lattice basis the signed minors are $q'_j/\det\Lambda$ up to an overall sign, so these numbers are integers.
Thus $\sum_{j\in F}(q'_j/\det\Lambda)a_j\in T$.
Multiplication by $|T|$ shows that $nq'$ is an integral relation among the $a_j$.
Let $w_1,\ldots,w_k$ be a basis of $W_F$ consisting of integral relations which hold eventually, and let $z/f(z)-q_0=\sum_{i=1}^k\lambda_iw_i$.
For all sufficiently large indices, $nq'+\sum_{i=1}^k\lfloor n\lambda_i\rfloor w_i$ is an integral relation.
After division by $n$ this vector tends to $q_0+\sum_{i=1}^k\lambda_iw_i=z/f(z)$.
For every $j\in F$ we have $0<z_j/f(z)<p_j$, so the $j$th entry of the integral relation is eventually strictly between $0$ and $\mathsf v_{a_j}(S)$.
The relation thus determines a nonempty proper zero-sum subsequence of $S$, a contradiction.
Finally, $\sum_q\alpha_q\le\sum_q\alpha_q f(q)=f(z)\le1$.
\end{proof}

For $q\in\mathcal Q_F$ we now bound $\left|\sum_{j\in F}c_j^*q_j\right|$.
Keep the order of the $s+1$ columns defining $q$ and replace the $x_j$ by $\pi(a_j)$.
Append a last row consisting of the average weights at the corresponding $a_j$.
By multilinearity the determinant is the average over all choices of one index of $S$ for each of these $s+1$ elements.
Each determinant in the average has absolute value at most $\Delta(S,c)$, since reordering its columns by increasing index preserves the absolute value.
Expansion along the last row and passage to the limit yield $\left|\sum_{j\in F}c_j^*q_j\right|\le\liminf\Delta(S,c)$.
For $z=\sum_q\alpha_q q$ as in Lemma~\ref{lem:full}, the triangle inequality and $\sum_q\alpha_q\le1$ yield $\left|\sum_{j\in F}c_j^*z_j\right|\le\liminf\Delta(S,c)$.
Letting $\sum_{j\in J}|p_j-z_j|\to0$ proves \eqref{eq:weighted} for $r=s$.

For $r<s$ we shall reduce the rank of the lattice by passing to a quotient of $G$.
Let $I\subseteq\{1,\ldots,|\supp(S)|\}$ with $|I|=h$ and suppose that the vectors $\pi(a_i)$, $i\in I$, are linearly independent.
Let $H=\langle a_i:i\in I\rangle$ and $E=\langle\pi(a_i):i\in I\rangle_{\R}$.
Denote by $P$ the orthogonal projection onto $E^\perp$ and by $B:\R^h\to E$ the linear map with columns $\pi(a_i)$, $i\in I$.
Let $D$ be the $h$-dimensional volume of the parallelepiped spanned by these columns, with $D=1$ for $h=0$.
The homomorphism $G/H\to P\Lambda$ defined by $g+H\mapsto P\pi(g)$ is surjective.
Let $T'$ be its kernel and let $\Lambda_E=\Lambda\cap E$.
We determine the order of $T'$ and the covolume of $P\Lambda$ to obtain
\begin{equation}\label{eq:quotient}
 |T'|=|T|\frac{D}{\det\Lambda_E},\qquad
 \det(P\Lambda)=\frac{\det\Lambda}{\det\Lambda_E},\qquad
 n'=\frac{|T'|}{\det(P\Lambda)}=nD.
\end{equation}
The map $T'\to\Lambda_E/\pi(H)$ defined by $g+H\mapsto\pi(g)+\pi(H)$ is surjective with kernel $(T+H)/H$.
The independence of the $\pi(a_i)$ implies that $T\cap H=\{0\}$, so $(T+H)/H\cong T$.
Since $\pi(H)$ has covolume $D$ in $E$, its index in $\Lambda_E$ is $D/\det\Lambda_E$.
Hence $|T'|=|T|D/\det\Lambda_E$, and $T'$ is the torsion subgroup of $G/H$ since $P\Lambda$ is torsion free.
The group $\Lambda/\Lambda_E$ is finitely generated and torsion free, so a basis of $\Lambda_E$ extends to a basis of $\Lambda$.
In orthonormal bases of $E$ and $E^\perp$ the basis matrix of $\Lambda$ is block upper triangular.
The first diagonal block represents the basis of $\Lambda_E$ and the second consists of the projections of the additional basis vectors.
These projections form a basis of $P\Lambda$, whence $\det\Lambda=\det\Lambda_E\det(P\Lambda)$ and $n'=nD$.
Orthogonal projection does not increase the covering radius.
If $h<s$, the Voronoi cell of $P\Lambda$ at zero lies in a ball in $E^\perp$ of radius tending to zero, so $\det(P\Lambda)\to0$.
If $h=s$, then $\det(P\Lambda)=1$.
Since $D\le1$, in either case $|T'|/n=D\det(P\Lambda)=o(1)$ whenever $h<s$ or $D\to0$.

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
We proceed by induction on $s$.
If $s=0$, then $|G|=n$ and the partial sums up to length $l-1$, including the empty sum, are distinct in $G$.
Thus $|\sum_i c_i|\le l\max_i|c_i|\le n\Delta(S,c)$.
For $s>0$ pass to a subsequence on which $|\sum_i c_i|/n-\Delta(S,c)$ tends to its upper limit.
Both summands are bounded by Lemma~\ref{lem:blocks} and Hadamard's inequality.
We may pass to a further subsequence on which both summands converge and the conclusions of Lemma~\ref{lem:blocks} hold.
If $J=\varnothing$, then $l/n\to0$ by \eqref{eq:tight}, which proves \eqref{eq:weighted}.
For $J\ne\varnothing$ we may also assume that the average weight at $a_j$ tends to $c_j^*$ for each $j\in J$.
For $r=s$, the expansion along the last row and Lemma~\ref{lem:full} yield \eqref{eq:weighted} by approximation in \eqref{eq:interior}.
Hence suppose $r<s$ and $\sum_{j\in J} c_j^*p_j>0$, since a zero limit already implies \eqref{eq:weighted}.

Let $F$ and $z$ be as in \eqref{eq:interior}, with $\rank X_F=r$ and $\sum_{j\in F} c_j^*z_j>0$.
For $I\subseteq F$, let $\Delta_I(S,c)$ denote the maximum in $\Delta(S,c)$ over those $i_0<\cdots<i_s$ for which $\{a_i:i\in I\}\subseteq\{g_{i_0},\ldots,g_{i_s}\}$.
We prove the bound
\begin{equation}\label{eq:restricted}
 \sum_{j\in F} c_j^*z_j\le
 \limsup\max_{\substack{I\subseteq F\\ |I|=r+1}}\Delta_I(S,c).
\end{equation}
In Proposition~\ref{prop:stable} the condition $|I|=r+1$ will exclude $r<d$ for minimal zero-sum sequences over $\B_m^{(d)}$ of length asymptotic to $b_dm^d$.

We first show that the rank of the columns $\pi(a_j)$, $j\in F$, is eventually $r+1$.
For each $F$ and $z$ in \eqref{eq:restricted} we may pass to a further subsequence on which the rank is constant, say $h$.
The limit of $\Delta(S,c)$ is unchanged, and the upper limit on the right of \eqref{eq:restricted} cannot increase.
Since $X_F$ has rank $r$, a minor of order $r$ has a nonzero limit if $r>0$.
Hence $h\ge r$.
For all sufficiently large indices, the kernel of the projected columns contains a basis of $W_F$, whence $h\le |F|-\dim W_F\le r+1$ by \eqref{eq:relations}.
Assume to the contrary that $h=r$.
Let $I\subseteq F$ index $r$ columns with independent limits.
For $r=0$ let $I=\varnothing$.
In the notation of \eqref{eq:quotient}, all $\pi(a_j)$ for $j\in F$ belong to $E$, so $a_j+H\in T'$.
Since $h=r<s$, we have $|T'|=o(n)$.
For $j\in F\setminus I$, let $k_j=|T'|\lfloor nz_j/|T'|\rfloor$.
Then $k_ja_j\in H$, and there are unique integers $k_i$, $i\in I$, such that $\sum_{i\in I} k_i a_i=-\sum_{j\in F\setminus I}k_ja_j$.
For $j\in F\setminus I$ we have $0\le nz_j-k_j<|T'|=o(n)$, so $k_j/n\to z_j$.
Applying $\pi$ and dividing by $n$, we obtain
\[
 \sum_{i\in I}(k_i/n)\pi(a_i)\longrightarrow-\sum_{j\in F\setminus I}z_jx_j=\sum_{i\in I}z_ix_i.
\]
Since the limits $x_i$, $i\in I$, are independent, $k_i/n\to z_i$ for every $i\in I$.
By \eqref{eq:interior} we eventually have $0<k_j<\mathsf v_{a_j}(S)$ for all $j\in F$, so $\prod_{j\in F}a_j^{k_j}$ is a nonempty proper zero-sum subsequence of $S$, a contradiction.

For $h=r+1$ the kernel of the projected columns has dimension $|F|-r-1$.
Since it contains $W_F$ eventually, \eqref{eq:relations} implies that the two spaces coincide for all sufficiently large indices.
Let $Y:\R^F\to\R^h$ be a surjective linear map with kernel $W_F$.
We maximize $\sum_{j\in F}c_j^*w_j$ subject to $w\ge0$ and $Yw=Yz$.
The set of such $w$ is closed and contains $z$.
If the set were not bounded, a sequence of such vectors with norms tending to infinity would, after normalization and passage to a subsequence, converge to a nonnegative unit vector in $\ker Y=W_F$, contrary to \eqref{eq:relations}.
Thus a maximum exists.
Let $w$ be a maximizer with $|\supp(w)|$ minimal.
The columns of $Y$ indexed by $\supp(w)$ are independent.
Indeed, a nonzero relation among them would allow us to vary $w$ a small distance in either direction along this relation.
By maximality the weighted sum would be constant along the line.
We could then move until a positive entry vanished, contradicting the minimality of $|\supp(w)|$.
Extend these columns to a basis indexed by $I\subseteq F$ of size $h$.
Let $Y_I$ be the submatrix with columns indexed by $I$ and let $w_I=(w_i)_{i\in I}$.
In this basis the rows of $Y$ are indexed by $I$ and $Y_I=\operatorname{id}$.
Let $v=Yz$ and $c_I^*=(c_i^*)_{i\in I}$.
Since $\supp(w)\subseteq I$, we have $v=Yw=Y_Iw_I=w_I$.
Comparing the weighted sums at $w$ and $z$, we obtain
\begin{equation}\label{eq:objective}
 v\ne 0,\qquad c_I^*\cdot v\ge\sum_{j\in F} c_j^*z_j>0.
\end{equation}
The matrix with columns $\pi(a_j)$, $j\in F$, has kernel $\ker Y$ eventually, so the columns indexed by $I$ are independent.
For the standard basis $(e_j)_{j\in F}$ of $\R^F$ we have $e_j-\sum_{i\in I}Y_{ij}e_i\in\ker Y$.
It follows that $\pi(a_j)=\sum_{i\in I}Y_{ij}\pi(a_i)$ for $j\in F$, or equivalently $(\pi(a_j))_{j\in F}=BY$.
The $s\times h$ matrix $B$ converges to the matrix $B_0$ with columns $x_i$, $i\in I$, and $X_F=B_0Y$.
Since $Y$ is surjective, $\rank B_0=\rank X_F=r=h-1$, so $D\to0$.
Moreover, $B_0v=X_Fz=0$ and $v\ne0$, whence $\ker B_0=\R v$.

We next construct a subsequence $V$ of $S$ with $\sigma(V)\in H$ and decompose the projection of $SV^{-1}$ to $G/H$.
For $i\in I$ let $b_i=\mathsf v_{a_i}(S)$, and for $j\in F\setminus I$ let $b_j=|T'|\lfloor\mathsf v_{a_j}(S)/|T'|\rfloor$.
Since $|T'|=o(n)$, we have $b_j/n\to p_j$ for all $j\in F$.
Let $V=\prod_{j\in F}a_j^{b_j}$ and $b=(b_j)_{j\in F}$.
For $j\in F\setminus I$, the inclusion $\pi(a_j)\in E$ implies $a_j+H\in T'$, so $b_ja_j\in H$.
Thus $\sigma(V)\in H$ and $\sigma(SV^{-1})=-\sigma(V)\in H$.
Successively removing minimal nonempty zero-sum subsequences from the projection of $SV^{-1}$ yields a factorization into minimal zero-sum sequences over $G/H$.
For each coset we distribute the elements of $SV^{-1}$ in that coset among the factors according to the multiplicity of the coset in each factor.
This partitions $SV^{-1}$ into blocks $U$ whose projections $\bar U$ are minimal zero-sum sequences.
We index the blocks separately, including equal blocks.
Since $\sigma(U)\in H$ and the $a_i$, $i\in I$, form a basis of $H$, each block determines a unique $k(U)\in\Z^h$, and we have
\begin{equation}\label{eq:lift}
 -\sigma(U)=\sum_{i\in I}k_i(U)a_i,\qquad
 \sum_U k(U)=Yb .
\end{equation}
For the second equality, $B\sum_Uk(U)=-\pi(\sigma(SV^{-1}))=\pi(\sigma(V))=BYb$ and $B$ is injective.
If $h<s$, then $\norm{P\pi(g)}\le1$ for every $g\mid U$ and the covering radius of $P\Lambda$ tends to zero.
Lemma~\ref{lem:blocks} in dimension $s-h$ yields $|U|=|\bar U|=O_s(n')=O_s(nD)$ uniformly in $U$.
If $h=s$, then $|U|=|\bar U|\le |T'|=nD$ by the finite group bound.
In both cases $\norm{Bk(U)}=\norm{\pi(\sigma(U))}\le |U|=O_s(nD)=o(n)$.
For linear maps let $\norm{\cdot}$ denote the operator norm induced by the Euclidean norms.
In an orthonormal basis of $E$ we have $|\det B|=D$.
Each minor of order $h-1$ has absolute value at most $1$ by Hadamard's inequality, so the formula for the inverse yields $\norm{B^{-1}}=O_s(1/D)$ and $\norm{k(U)}=O_s(n)$.
Let $t_U=\langle k(U),v\rangle/(n\norm{v}^2)$.
Since $\norm{B_0k(U)}\le\norm{B_0-B}\norm{k(U)}+\norm{Bk(U)}=o(n)$ uniformly in $U$, and $B_0$ is injective on $v^\perp$, the component of $k(U)/n$ perpendicular to $v$ tends uniformly to zero.
Hence
\begin{equation}\label{eq:line}
 k(U)/n=t_Uv+o(1),\qquad |t_U|\le\frac{\norm{k(U)}}{n\norm{v}}=O_{s,v}(1).
\end{equation}

We claim that
\begin{equation}\label{eq:large}
 \liminf\max_U |t_U|\ge 1.
\end{equation}
Assume to the contrary that for some $\epsilon>0$ we have $|t_U|\le1-\epsilon$ for every block along a subsequence.
Let $\lambda_U=1/2$ for each block.
Then $\sum_U\lambda_Uk(U)=Yb/2$ by \eqref{eq:lift}.
If more than $h$ of the $\lambda_U$ lie in $(0,1)$, the corresponding vectors $k(U)$ are linearly dependent.
We can vary these $\lambda_U$ along a nonzero relation until one reaches $0$ or $1$, keeping $\sum_U\lambda_Uk(U)$ unchanged and all $\lambda_U$ in $[0,1]$.
After finitely many repetitions at most $h$ entries are fractional.
For these entries the same argument with the scalars $t_U$ in place of $k(U)$ preserves $\sum_U\lambda_Ut_U$ and reduces the number of fractional entries to at most one.
After rounding the last fractional entry, if any, to a nearest integer, the change $\theta$ in the scalar sum satisfies $|\theta|\le(1-\epsilon)/2$.
The first reduction preserves $\sum_U\lambda_Uk(U)=Yb/2$ exactly.
In the scalar reduction and the final rounding at most $h$ entries change, each by at most $1$.
Thus the error in replacing the change in $\sum_U\lambda_Uk(U)/n$ by $\theta v$ is at most $h\max_U\norm{k(U)/n-t_Uv}=o(1)$ by \eqref{eq:line}.
For the subfamily $\mathcal U$ of blocks with final value $\lambda_U=1$ we obtain
\[
 \frac1n\sum_{U\in\mathcal U} k(U)
 =\frac{Yb}{2n}+\theta v+o(1),\qquad |\theta|\le (1-\epsilon)/2.
\]

We now find a subsequence of $V$ whose sum is $-\sum_{U\in\mathcal U}\sigma(U)$.
For $j\in F\setminus I$, let $l_j$ be a nearest multiple of $|T'|$ to $b_j/2+n\theta z_j$.
Since $a_j+H\in T'$ and $|T'|\mid l_j$ for each such $j$, we have $\sum_{j\in F\setminus I}l_ja_j\in H$.
Thus there are unique integers $l_i$, $i\in I$, with
\[
 \sum_{j\in F}l_j a_j=-\sum_{U\in\mathcal U}\sigma(U).
\]
Applying $\pi$ and using \eqref{eq:lift} and injectivity of $B$, we obtain $Y(l_j)_{j\in F}=\sum_{U\in\mathcal U}k(U)$.
For $j\in F\setminus I$ the rounding error in $l_j/n$ is at most $|T'|/(2n)=o(1)$.
Since $v=Yz$ and $Y_I=\operatorname{id}$, subtracting the contribution of $F\setminus I$ from both sides yields $l_j/n=b_j/(2n)+\theta z_j+o(1)$ also for $j\in I$.
For each $j\in F$, both $l_j/n$ and $(b_j-l_j)/n$ are at least $(p_j-(1-\epsilon)z_j)/2+o(1)$, which is positive eventually by \eqref{eq:interior}.
Hence $\prod_{j\in F}a_j^{l_j}$ is a nonempty proper subsequence of $V$ and its product with the blocks in $\mathcal U$ is a proper zero-sum subsequence of $S$, a contradiction.

By \eqref{eq:large}, for all sufficiently large indices there is a block $U$ for which $|t_U|$ is maximal.
We estimate $|c_I^*\cdot k(U)|/n$ by applying the induction hypothesis to $\bar U$.
For each $g\mid U$ let the corresponding index in $\bar U$ have weight
\[
 c'(g)=-D\, c_I^*\cdot B^{-1}(\operatorname{id}-P)\pi(g).
\]
The resulting vector $c'$ assigns weights to indices of $\bar U$, so distinct representatives of a coset may have different weights.
Since $D\norm{B^{-1}}=O_s(1)$ and $\norm{c_I^*}\le\sqrt h$, the absolute values of all weights are bounded in terms of $s$.
The covering radius of $P\Lambda$ tends to zero.
After dividing the weights by a common positive bound, we may therefore use \eqref{eq:weighted} in dimension $s-h$.
Multiplying back by the same bound preserves the error $o(1)$.
For $s=h$ the finite group bound holds without an error term even when $n'$ stays bounded.
In sums over $g\mid U$ we count each $g$ with multiplicity $\mathsf v_g(U)$.
By \eqref{eq:lift}, $\pi(\sigma(U))=-Bk(U)\in E$, whence $\sum_{g\mid U}c'(g)=D\,c_I^*\cdot k(U)$.
Since $n'=nD$ by \eqref{eq:quotient}, we obtain
\[
 \frac{|c_I^*\cdot k(U)|}{n}
 =\frac{\big|\sum_{g\mid U}c'(g)\big|}{nD}
 \le \Delta(\bar U,c')+o(1).
\]
We compare the determinants for $\bar U$ with those for $S$.
Let $g'_0,\ldots,g'_{s-h}$ be elements at distinct indices of $U$ and let $y_j=\pi(g'_j)$.
In orthonormal bases of $E$ and $E^\perp$ we have
\[
 \left|\det\begin{pmatrix}
  B&y_0&\cdots&y_{s-h}\\
  (c_I^*)^{\mathsf T}&0&\cdots&0
 \end{pmatrix}\right|
 =
 \left|\det\begin{pmatrix}
  Py_0&\cdots&Py_{s-h}\\
  c'(g_0')&\cdots&c'(g_{s-h}')
 \end{pmatrix}\right|.
\]
Indeed, for each $j$ the component of $y_j$ in $E$ is $(\operatorname{id}-P)y_j$.
Subtracting from $(y_j,0)$ the linear combination of the first $h$ columns with multipliers $B^{-1}(\operatorname{id}-P)y_j$ transforms this column into $(Py_j,c'(g_j')/D)$.
Expansion along the first $h$ rows contributes the factor $D$ in absolute value.
Restoring the original weights on the columns of $U$ changes the determinant by $O_s(D)$, since every corresponding minor contains all columns of $B$ and the other columns have norm at most $1$.
Replacing $c_i^*$ by the current average at $a_i$ changes the determinant by $o(1)$, since the minors in the expansion along the last row are bounded.
Since $a_i\nmid SV^{-1}$ for $i\in I$, all indices used in the averages at the $a_i$ are disjoint from those of $U$.
By multilinearity the resulting determinant is an average of determinants with absolute value at most $\Delta_I(S,c)$.
Hence $\Delta(\bar U,c')\le\Delta_I(S,c)+o(1)$.
By \eqref{eq:line} and \eqref{eq:objective}, $|c_I^*\cdot k(U)|/n=|t_U|\,c_I^*\cdot v+o(1)$.
Since $|t_U|$ is maximal, \eqref{eq:large} yields $\liminf |t_U|\ge1$.
Thus $\sum_{j\in F}c_j^*z_j\le c_I^*\cdot v\le\limsup\Delta_I(S,c)$ on the subsequence under consideration, proving \eqref{eq:restricted}.
For every $F$ the right side of \eqref{eq:restricted} is at most $\lim\Delta(S,c)$.
Letting $\sum_{j\in J}|p_j-z_j|\to0$ proves \eqref{eq:weighted} on the subsequence realizing the upper limit of $|\sum_i c_i|/n-\Delta(S,c)$.
\end{proof}

\section{Sequences of nearly maximum length}

\begin{proposition}\label{prop:stable}
Let $S$ be a minimal zero-sum sequence over $\B_m^{(d)}$ such that $|S|/m^d\to b_d$ as $m\to\infty$.
After passage to a subsequence there are distinct elements $a_0,\ldots,a_d$ of $\supp(S)$ and a regular simplex with vertices $u_0,\ldots,u_d$ on the unit sphere and centre zero such that
\begin{equation}\label{eq:regular}
 a_i/m\longrightarrow u_i,\qquad
 \mathsf v_{a_i}(S)/m^d\longrightarrow b_d/(d+1)\quad(0\le i\le d).
\end{equation}
\end{proposition}
\begin{proof}
We first prove that the vectors $x_j$ with $j\in J$ span $\R^d$.
By Lemma~\ref{lem:blocks} with $G=\Z^d$ and $\pi(g)=g/m$, we may pass to a subsequence on which \eqref{eq:tight} and \eqref{eq:relations} hold.
Then $n=m^d$ and $\sum_{j\in J}p_j=b_d$.
Let $r=\dim\langle x_j:j\in J\rangle_{\R}$ and assume to the contrary that $r<d$.
For $c_i=1$ we have $|S|/m^d\le\Delta(S,c)+o(1)$ by \eqref{eq:weighted}, so $\Delta(S,c)\to b_d$ since $\Delta(S,c)\le b_d$.
We may therefore use \eqref{eq:restricted} for each approximation in \eqref{eq:interior} with $\rank X_F=r$.
Consider the tuples of $d+1$ vectors in the closed unit ball whose first $r+1$ vectors are linearly dependent.
Since $r+1\le d$, any $r+1$ vertices of a regular simplex attaining $b_d$ are independent.
Hence the maximum of $V$ on this compact set is strictly less than $b_d$.
For a finite $F$, pass first to a subsequence realizing the upper limit in \eqref{eq:restricted}.
There are only finitely many choices of $I\subseteq F$, so on a further subsequence the maximizing $I$ is constant.
In each maximizing determinant, order the columns corresponding to the $a_i$ with $i\in I$ first, in increasing order of $i$.
By compactness we may pass to a further subsequence on which all remaining columns converge.
The first $r+1$ limiting vectors are the $x_i$ for $i\in I$ and hence are dependent.
Thus the right side of \eqref{eq:restricted} is bounded by the same maximum of $V$ for every $F$.
Letting $\sum_{j\in J}|p_j-z_j|\to0$ now yields $\sum_{j\in J}p_j<b_d$, a contradiction.

We next show that every $q\in\mathcal Q_F$ satisfies $\sum_j q_j=b_d$ whenever $F\subseteq J$ is finite and $\rank X_F=d$.
The finite sets increasing to $J$ in \eqref{eq:interior} eventually contain $F$.
Extend $q$ by zeros to each such set.
Since $z_j\to p_j>0$ on $\supp(q)$, there is an $\eta>0$ independent of the approximation such that $z-\eta q\ge0$ eventually.
By the decomposition of nonnegative relations in Section~\ref{sec:arbitrary}, $z-\eta q$ is a nonnegative linear combination of vectors of signed minors on the enlarged set.
The sum of the multipliers in this combination is at most $1-\eta$ by Lemma~\ref{lem:full} applied to $z$.
The entries of each vector of minors sum to at most $b_d$ by the bound for $V$.
It follows that
\[
 \sum_j z_j\le b_d-\eta\Big(b_d-\sum_j q_j\Big).
\]
Since $\sum_j z_j\to b_d$ and $\eta>0$, we obtain $\sum_j q_j=b_d$.

We now determine the possible values of $x_j$.
Let $F$ and $z$ satisfy \eqref{eq:interior} with $\rank X_F=d$.
Since $z>0$, some $q\in\mathcal Q_F$ has a positive multiplier in a decomposition of $z$.
Since $\sum_j q_j=b_d$, equality holds in the bound for $V$.
Thus the $d+1$ columns defining $q$ are the vertices $u_0,\ldots,u_d$ of a regular simplex on the unit sphere with centre zero, and the corresponding entries of $q$ are positive.
For any other $j\in J$, express $-x_j$ as a linear combination of $u_0,\ldots,u_d$.
Since $\sum_{i=0}^d u_i=0$, subtracting the smallest multiplier from each multiplier does not change the vector $-x_j$.
The new multipliers are nonnegative and at least one of them, say the one at $u_i$, is zero.
The $d$ vertices $u_k$ with $k\ne i$ are independent.
The relation expressing $-x_j$ in terms of these vertices is therefore proportional to a nonnegative vector of signed minors.
The entries of this vector of minors sum to $b_d$, so the $d$ vertices together with $x_j$ form a regular simplex with centre zero.
Hence $x_j=-\sum_{k\ne i}u_k=u_i$.

Finally we prove that each vertex corresponds to just one index in $J$.
Assume to the contrary that $x_j=x_k$ for a simplex index $j$ and a further index $k$.
Let $F_0$ consist of the $d+1$ simplex indices and $k$, and let $(e_i)_{i\in F_0}$ be the standard basis of $\R^{F_0}$.
Let $q,q'\in\mathcal Q_{F_0}$ correspond to the original simplex and to the simplex obtained by replacing $j$ by $k$.
Since the vertices of each simplex sum to zero and any $d$ are independent, the positive entries of $q$ and $q'$ are all equal to $b_d/(d+1)$.
Thus $q-q'=(b_d/(d+1))(e_j-e_k)$.
Extend $q$ and $q'$ by zeros to the sets in \eqref{eq:interior} containing $F_0$.
Since $p_i>0$ for $i\in F_0$, there is an $\eta>0$ such that $z\ge\eta(q+q')$ eventually.
Applying the decomposition of Section~\ref{sec:arbitrary} to the nonnegative relation $z-\eta(q+q')$, we obtain $z=\sum_w\alpha_w w$ with $\alpha_q,\alpha_{q'}\ge\eta$.
The entries of every $w$ in this representation sum to $b_d$, whence $\sum_w\alpha_w=\sum_j z_j/b_d\to1$.
For the functional $f$ of Lemma~\ref{lem:full} on the current set of indices, \eqref{eq:height} yields
\[
 0\le\eta\big(f(q)+f(q')-2\big)
 \le\sum_w\alpha_w(f(w)-1)
 \le 1-\sum_w\alpha_w\longrightarrow0.
\]
Since $f(q),f(q')\ge1$, both tend to $1$.

We show that $f(q)=f(q')$ on every such set of indices.
A sufficiently small positive multiple of $q+q'$ satisfies \eqref{eq:interior} on $F_0$, so $W_{F_0}$ has codimension one in $\ker X_{F_0}$ by Lemma~\ref{lem:full}.
Every eventual integral relation on $F_0$ extends by zeros to the larger set.
Thus the restriction of $f$ to $\ker X_{F_0}$ vanishes on $W_{F_0}$ and is nonzero since $f(q)\ge1$.
All these restrictions are proportional, so $f(q)/f(q')$ is independent of the larger set and equals its limit $1$.
It follows that $q-q'\in W_{F_0}$ and hence $e_j-e_k\in W_{F_0}$.
In a basis of $W_{F_0}$ consisting of eventual integral relations, the rational vector $e_j-e_k$ has rational multipliers.
For a positive common denominator $t$ of these multipliers we obtain $t(a_j-a_k)=0$ eventually.
Since $\Z^d$ is torsion free, $a_j=a_k$, a contradiction.
After relabelling the $d+1$ indices, \eqref{eq:tight} yields $\sum_{i=0}^d p_i u_i=0$ and $\sum_{i=0}^d p_i=b_d$.
Since $\ker(u_0,\ldots,u_d)=\R(1,\ldots,1)$, we obtain $p_i=b_d/(d+1)$ for $0\le i\le d$, proving \eqref{eq:regular}.
\end{proof}

\begin{lemma}\label{lem:expand}
Let $m\to\infty$ and let $S$ be a minimal zero-sum sequence over $\B_m^{(d)}$ with $|S|/m^d\to b_d$.
Suppose that distinct $a_0,\ldots,a_d\in\supp(S)$ satisfy \eqref{eq:regular} for the vertices $u_0,\ldots,u_d$ of a regular simplex on the unit sphere with centre zero.
For all sufficiently large $m$, either $\supp(S)=\{a_0,\ldots,a_d\}$ or there is a longer minimal zero-sum sequence supported on $\{a_0,\ldots,a_d\}$.
\end{lemma}
\begin{proof}
For $H=\langle a_1,\ldots,a_d\rangle$, we first determine the order of $a_0+H$.
Let $A=(a_1,\ldots,a_d)$ and $D=|\det A|$.
The $d+1$ signed minors of the limiting simplex have equal absolute values with sum $b_d$, so $D/m^d\to b_d/(d+1)$.
For sufficiently large $m$ we thus have $\det A\ne0$ and $|\Z^d/H|=D$.
Let $\beta=-A^{-1}a_0$ and $h_i=\mathsf v_{a_i}(S)$ for $0\le i\le d$.
By \eqref{eq:regular} and $\sum_{i=0}^d u_i=0$, we have $\beta\to(1,\ldots,1)^{\mathsf T}$ and $h_i/D\to1$.
Let $t$ be the order of $a_0+H$.
Assume to the contrary that $t<D$.
Then $t\le D/2$ since $t\mid D$.
Moreover, $ta_0\in H=A\Z^d$ implies $t\beta\in\Z^d$.
For large $m$ we have $t<h_0$ and $0<t\beta_i\le D\beta_i/2<h_i$ for $1\le i\le d$.
Thus $ta_0+\sum_{i=1}^d t\beta_i a_i=0$ yields a nonempty proper zero-sum subsequence of $S$, a contradiction.
Hence $t=D$ and $D\beta$ has positive integral entries for large $m$.
Let $S_0=a_0^D\cdot\prod_{i=1}^d a_i^{D\beta_i}$.
Then $\sigma(S_0)=D(a_0+A\beta)=0$.
The multiplicity of $a_0$ in any nonempty zero-sum subsequence of $S_0$ is a multiple of $D$, and it is positive by independence of $a_1,\ldots,a_d$.
It must therefore equal $D$, which forces all the remaining multiplicities and proves minimality.

We next express each element other than $a_0,\ldots,a_d$ as a sum of at least two of these vectors, allowing repetitions.
Let $R=S(a_0^{h_0}\cdot \ldots \cdot a_d^{h_d})^{-1}$.
Then $|R|=|S|-\sum_{i=0}^d h_i=o(D)$ by \eqref{eq:regular}.
For all $x\in\B_m^{(d)}$, the entries of $y=A^{-1}x$ satisfy
\begin{equation}\label{eq:coordinate}
 |y_i|\le \sqrt{2d/(d+1)}+o(1).
\end{equation}
For $\mathbf 1=(1,\ldots,1)^{\mathsf T}\in\R^d$, the Gram matrix of $u_1,\ldots,u_d$ is $((d+1)\operatorname{id}-\mathbf 1\mathbf 1^{\mathsf T})/d$.
Its inverse is $d(\operatorname{id}+\mathbf 1\mathbf 1^{\mathsf T})/(d+1)$, whose diagonal entries are the squared row norms of $(u_1,\ldots,u_d)^{-1}$.
Since $y=(A/m)^{-1}(x/m)$, $\norm{x/m}\le1$ and $A/m\to(u_1,\ldots,u_d)$, the Cauchy--Schwarz inequality yields \eqref{eq:coordinate} uniformly in $x$.

Since $a_0+H$ has order $D$, for each $x\mid R$ there is a unique $j\in\{0,\ldots,D-1\}$ with $x+ja_0\in H$.
For $1\le j\le D/2$ we have $j\beta-y=-A^{-1}(x+ja_0)\in\Z^d$.
By \eqref{eq:coordinate}, $j\beta_i-y_i\ge\beta_i-|y_i|>-1$ for large $m$.
Thus $0\le j\beta_i-y_i\le D\beta_i/2+|y_i|<h_i$ and $j<h_0$.
The relation $x+ja_0+A(j\beta-y)=0$ contradicts minimality.
For $j=0$ let $t_x=0$.
For $j>D/2$ let $t_x=D-j$.
Since $D\beta$ and $y-j\beta$ are integral and $t_x\ge1$, we have $y+t_x\beta\in\Z_{\ge0}^d$ by the same lower bound.
Hence $x=t_x a_0+A(y+t_x\beta)$.
With the maximum equal to zero if $R$ is empty, we have
\begin{equation}\label{eq:small}
 \max_{x\mid R}t_x=o(D).
\end{equation}
Otherwise, there is an $\epsilon>0$ such that along a subsequence some $x\mid R$ satisfies $t_x\ge\epsilon D$.
For such an $x$ we have $t_x>0$ and hence $D/2<j=D-t_x\le(1-\epsilon)D<h_0$ for large $m$.
For $1\le i\le d$, the integer $j\beta_i-y_i$ satisfies $0\le j\beta_i-y_i\le(1-\epsilon)D\beta_i+|y_i|<h_i$.
The relation $x+ja_0+A(j\beta-y)=0$ then contradicts the minimality of $S$.

For $j=0$ we have $x\in H$, so $y=A^{-1}x$ is integral and \eqref{eq:coordinate} yields $y_i\in\{-1,0,1\}$.
We show that $y\ge0$.
By the inverse Gram matrix, the squared norm of the difference of any two distinct rows of $(u_1,\ldots,u_d)^{-1}$ is $2d/(d+1)$.
Thus $|y_i-y_k|\le\sqrt{2d/(d+1)}+o(1)<2$ for large $m$, so $1$ and $-1$ cannot both be entries of $y$.
If $y\le0$, then $x+A(-y)=0$ yields a nonempty proper zero-sum subsequence of $S$, since $-y_i\le1<h_i$ for every $i$.
It follows that $y\ge0$.
In both cases $x=t_x a_0+A(y+t_x\beta)$ with $t_x$ and all entries of $y+t_x\beta$ nonnegative integers.
This expression has at least two summands, since $0\nmid S$ and $a_i\nmid R$ for $0\le i\le d$.

We now show that replacing each $x\mid R$ in $S$ by the summands of $t_x a_0+A(y+t_x\beta)$ produces exactly $S_0$.
The resulting sequence has sum zero, and reduction modulo $H$ shows that the multiplicity of $a_0$ is a positive multiple of $D$.
Since $a_1,\ldots,a_d$ are independent, this multiplicity determines all the others.
Thus the expanded sequence is a positive integral power of $S_0$.
Assume to the contrary that the exponent is at least two.
Counting the elements of $R$ with their multiplicities, we obtain $\sum_{x\mid R}t_x\ge2D-h_0=(1+o(1))D$.
Add the $t_x$ in any order and stop when the sum first reaches or exceeds $D/2$.
By \eqref{eq:small} the last summand is $o(D)$, so the corresponding subsequence $U\mid R$ satisfies $\sum_{x\mid U}t_x=D/2+o(D)$.
Let $W$ be the expansion of $U$.
Then $\sigma(W)=\sigma(U)$ and $\mathsf v_{a_0}(W)=D/2+o(D)$.
For $1\le i\le d$, each $x\mid U$ contributes $t_x\beta_i+(A^{-1}x)_i$ to $\mathsf v_{a_i}(W)$.
Since $|R|=o(D)$, \eqref{eq:coordinate} yields $\mathsf v_{a_i}(W)=\beta_i\sum_{x\mid U}t_x+O_d(|R|)=D/2+o(D)$.
Thus $W\mid S_0$ and $0<\mathsf v_{a_i}(S_0W^{-1})=D/2+o(D)<h_i$ for every $0\le i\le d$.
Consequently $U\cdot S_0W^{-1}$ is a nonempty proper subsequence of $S$ with sum $\sigma(U)-\sigma(W)=0$, a contradiction.
The expanded sequence is therefore $S_0$, and $|S_0|>|S|$ whenever $R$ is nonempty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:small} yields $\liminf_{m\to\infty}\D(\B_m^{(d)})/m^d\ge b_d$.
Let $S$ be an extremal sequence over $\B_m^{(d)}$.
For $G=\Z^d$, $\pi(g)=g/m$ and $c_i=1$, Theorem~\ref{thm:weighted} yields $|S|/m^d\le\Delta(S,c)+o(1)\le b_d+o(1)$.
Hence $\D(\B_m^{(d)})/m^d\to b_d$.
Assume to the contrary that for arbitrarily large $m$ there is an extremal sequence $S$ with $|\supp(S)|\ne d+1$.
Along a sequence of such radii tending to infinity, we may pass to a subsequence for which \eqref{eq:regular} holds by Proposition~\ref{prop:stable}.
Since $|\supp(S)|\ne d+1$, Lemma~\ref{lem:expand} yields a minimal zero-sum sequence longer than $S$ for all sufficiently large radii in this subsequence, a contradiction.
Thus every extremal sequence has support of size $d+1$ for all sufficiently large $m$.
It follows that $\D(\B_m^{(d)})=\D^{(d+1)}(\B_m^{(d)})$, and Proposition~\ref{prop:small} yields the error term $O_d(m^{d-1})$.
\end{proof}

\section{Small radii}\label{sec:small}

\begin{proposition}
We have $\D(\B_2^{(2)})=\D^{(3)}(\B_2^{(2)})=5$, and there are extremal sequences over $\B_2^{(2)}$ with five distinct elements.
\end{proposition}
\begin{proof}
For the upper bound let $S$ be a minimal zero-sum sequence over $\B_2^{(2)}$ with $|S|\ge2$.
Let $e_1,e_2$ be the standard basis of $\R^2$.
Since $0\nmid S$ and every $(x_1,x_2)\in\B_2^{(2)}$ satisfies $|x_1|+|x_2|\le2$, each element of $S$ is a sum of one or two vectors in $\{\pm e_1,\pm e_2\}$.
For $i\in\{1,2\}$ the number of summands $e_i$ equals the number of summands $-e_i$ by $\sigma(S)=0$.
Pair the summands of opposite signs for each $i$.
Form a graph on the indices of $S$ by joining the two indices of each pair, allowing parallel edges.
The elements belonging to any component sum to zero, since all summands in that component are paired within it.
Minimality implies that the graph is connected, and the degrees are one or two.
Hence the graph is a path or a cycle.

We show that the graph has at most four edges.
Traverse the path or cycle in one direction and label each edge by the summand at its initial vertex.
If two edges had the same label, the vertices from the end of the first edge to the beginning of the second would form a nonempty proper subsequence of $S$.
The summands on the internal edges cancel in pairs, and the two boundary summands are opposite.
This contradicts minimality, so all edge labels are distinct and $|S|\le5$.

The two sequences
\[
 (-2,0)\cdot(1,-1)^2\cdot(0,1)^2
 \quad\text{and}\quad
 (-2,0)\cdot(1,0)\cdot(1,1)\cdot(0,-2)\cdot(0,1)
\]
have length $5$ and sum zero.
In a zero-sum subsequence of the first, the multiplicities of $(1,-1)$ and $(0,1)$ must both equal twice the multiplicity of $(-2,0)$.
Thus the first sequence is minimal.
In the second, the elements on the two axes form a zero-sum free sequence.
A nonempty zero-sum subsequence must therefore contain $(1,1)$.
The remaining elements must contribute $-1$ in each coordinate, which requires both elements on each axis.
Hence the second sequence is also minimal.
\end{proof}

Enumeration yields $\D(\B_3^{(2)})=\D^{(3)}(\B_3^{(2)})=14$ and $\D(\B_2^{(3)})=\D^{(4)}(\B_2^{(3)})=11$.
These values are attained by the sequences
\[
 (-1,2)^6\cdot(0,-3)^5\cdot(2,1)^3
 \quad\text{and}\quad
 (0,0,-2)^3\cdot(0,-1,1)^4\cdot(-1,1,1)^2\cdot(1,1,0)^2 .
\]
Both sequences have sum zero.
The determinant of the first two support vectors in the first example is $3$, and that of the first three support vectors in the second example is $2$.
Thus each matrix of support vectors has a one-dimensional kernel.
Since $\gcd(6,5,3)=\gcd(3,4,2,2)=1$, the argument in Proposition~\ref{prop:small} proves minimality in both cases.

We describe the enumeration for the upper bounds.
Order the nonzero elements of $\B_m^{(d)}$ lexicographically.
For each possible smallest element $x$, start with $T=x$, $\Sigma_0(T)=\{0,x\}$ and $A=\{y\in\B_m^{(d)}\setminus\{0\}:y\ge x\}$.
By Lemma~\ref{lem:steinitz}, every minimal zero-sum sequence over the ball can be ordered with partial sums in $[-dm,dm]^d$.
The partial sums, including the empty sum but excluding the final sum, are distinct by minimality.
Thus the length is at most $(2dm+1)^d$, and the recursion stops if a zero-sum free sequence reaches this length.
At a node $(T,A)$, the sequence $T$ is zero-sum free.
A completion is a minimal zero-sum sequence $S$ with $T\mid S$ and $\supp(ST^{-1})\subseteq A$.
Let $s=\sigma(T)$ and $A'=\{y\in A:\langle y,s\rangle<0\}$.
Since $\sigma(ST^{-1})=-s$ and $\langle-s,s\rangle<0$, every completion satisfies $\supp(ST^{-1})\cap A'\ne\varnothing$.
For each $y\in A'$ in increasing order, consider the completions with $y=\min(\supp(ST^{-1})\cap A')$.
If $y=-s$, then $\sigma(T\cdot y)=0$.
A nonempty proper zero-sum subsequence of $T\cdot y$ would either divide $T$ or have a nonempty zero-sum complement dividing $T$.
Both alternatives contradict the fact that $T$ is zero-sum free.
We count $T\cdot y$ and end the branch, since no proper extension of $T\cdot y$ is minimal.
If $y\ne-s$ and $-y\in\Sigma_0(T)$, then $T\cdot y$ contains a nonempty proper zero-sum subsequence, so we discard this branch.
In the remaining case $-y\notin\Sigma_0(T)$, whence $T\cdot y$ is zero-sum free.
Continue with $T\cdot y$, the sum set $\Sigma_0(T)\cup(y+\Sigma_0(T))$ and $A\setminus\{u\in A':u<y\}$.
The smallest element in $A'$ among the additional elements is uniquely determined at each node, and the new set still contains $y$.
Thus the recursion permits repetitions and counts each minimal zero-sum sequence of length at least two exactly once.
For $(d,m)=(2,3)$ the recursion visits $38391$ nonempty zero-sum free nodes and counts $8$ sequences of maximum length, all with support of size $3$.
For $(d,m)=(3,2)$ it visits $23220$ such nodes and counts $48$ sequences of maximum length, all with support of size $4$.

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}